\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\title{Noncompact extremizers for union-closed families}
\author{Christopher D. Long}
\date{23 December 2026}
\hypersetup{pdftitle={Noncompact extremizers for union-closed families},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Bruhn and Schaudt asked whether every union-closed family minimizing
maximum degree at fixed size is compact. Six sets give a negative answer.
Even if deletion of any point must merge two sets, the sizes admitting
a noncompact extremizer have lower density at least one half.
The existence of a compact extremizer at infinitely many sizes is
equivalent to Frankl's conjecture.
\end{abstract}
\section{Six sets}
For $m\ge2$ let $\phi(m)$ be the minimum possible maximum point degree
in a union-closed family $\F$ of $m$ distinct finite sets. A point's degree
counts the sets containing it. Put $n=|\bigcup\F|$. Following Bruhn
and Schaudt \cite[Question 39]{bs}, the family is compact if
$n=\lceil\log_2 m\rceil$. Call a point essential if two members differ
precisely in that point. An inessential point can be erased without
changing the row count or increasing any remaining degree. Thus a
minimum-ground extremizer has only essential points. Such a family is
separating, meaning distinct points have distinct incidence columns.

\begin{theorem}\label{six}
The first size admitting a separating noncompact extremizer is six.
There is such an example with every point essential.
\end{theorem}
\begin{proof}
In a separating family order the points by nondecreasing degree.
For each $i<n$ the union of rows missing $i$ contains every later
point, since no later column is contained in column $i$. These $n-1$
unions are distinct from one another and from the top. All contain
point $n$, so the maximum degree is at least $n$.

Identifying equal columns preserves the number of rows and the maximum degree. The known value $\phi(6)=4$ appears in \cite[Eq.~(15)]{bs}.
For a direct lower bound assume separation.
Only $n=3$ needs attention, as $2^n\ge6$. The two missing rows of the three-cube
must cover all points to reduce every degree to at most three.
The top is present, so at least one missing row is a pair. One of
its singletons must also be missing by union closure, a contradiction.
Now take
\[
          \{\varnothing,123,124,134,234,1234\},
\]
where digits denote points. Two distinct triples unite to the top,
each degree is four, and the top and its four neighbours witness
essentiality. Yet $6\le2^3$. At sizes two through five, maximum
degrees $1,2,2,3$ are attainable by the one-cube, the two-cube
without one singleton, the two-cube, and the empty set with all pairs
and the top on three points. The separating bound excludes any smaller
example.
\end{proof}

\newpage
\section{How often does compactness fail?}
Pulaj, Raymond and Theis \cite[Conjecture 2.3]{prt} ask in effect
whether \emph{some} extremizer is compact at every size. Their
question remains open. At size six, removing $1$ and $12$ from the
three-cube gives a compact extremizer as well.

\begin{theorem}\label{density}
Let $E$ consist of sizes with a noncompact extremizer in which
every point is essential. Then
$\liminf_{M\to\infty}|E\cap[1,M]|/M\ge1/2$.
If Frankl's conjecture fails, every sufficiently large size is in $E$
and no sufficiently large extremizer is compact.
\end{theorem}
\begin{proof}
Deleting a minimal row preserves union closure. Adding a new top with
a fresh point increases the maximum degree by one. Hence for $m\ge3$,
$\phi(m)-\phi(m-1)\in\{0,1\}$, as in \cite[Lemma 37]{bs}.
At a jump, start from a minimum-ground optimizer for $m-1$ and add
such a top. The result is optimal and every point stays essential,
including the new point by comparison with the old top.
The enlarged family uses at least $1+\lceil\log_2(m-1)\rceil$ points. Thus it is
noncompact unless $m-1$ is a power of two. There are
$\phi(M)-1$ jumps through $M$, giving the claimed lower density
if Frankl's conjecture holds.

Otherwise take a counterexample of size $b$ and maximum relative
frequency $p<1/2$. Choose $a$ so large that $p+2b^{-a}<1/2$.
Put $h=1+b^{-a}$. For large $m$ begin with a product of
$j=\lfloor\log_b m\rfloor$ copies on disjoint grounds. On disjoint
groups of $a$ factors replace the product of those factors by that
product with a fresh top added. This multiplies size by $h$ per group,
and the largest frequency stays at most $p+b^{-a}$. Since
$j\ge a\lceil\log_h b\rceil$ eventually, we can reach size $s$
with $s\le m<hs$. Append $m-s$ fresh tops successively to reach
$m$ with maximum frequency at most $p+2b^{-a}$.

By Reimer's theorem \cite{reimer}, an extremizer on $n$ points satisfies
$\phi(m)/m\ge (\log_2 m)/(2n)$. Thus $n/\log_2 m\ge 1/(2p+4b^{-a})>1$ for all large $m$. Choose a minimum-ground
extremizer to obtain essentiality.
\end{proof}

\begin{corollary}
Frankl's conjecture holds if and only if infinitely many sizes admit
a compact extremizer.
\end{corollary}
\begin{proof}
Under Frankl every power set is extremal. Conversely use Theorem~\ref{density}.
\end{proof}

\paragraph{Disclosure.}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with the mathematics, verification
and writing. The text is primarily AI-generated.

\end{document}